\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,enumitem,microtype}
\usepackage[margin=1in]{geometry}
\usepackage[unicode,colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Geometric Breuil--M\'ezard Conjecture Proven in Every Dimension for Potentially Crystalline Lifts at Coprime Odd Primes},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\cO}{\mathcal O}
\newcommand{\kappaF}{\mathbb F}
\newcommand{\Sp}{\operatorname{Spec}}

\newcommand{\GL}{\mathrm{GL}}
\newcommand{\HT}{\mathrm{HT}}
\newcommand{\crys}{\mathrm{crys}}
\newcommand{\pst}{\mathrm{pst}}
\newcommand{\cyc}{\operatorname{cyc}}
\newcommand{\M}{\mathcal M}
\newcommand{\Kc}{\mathcal K}
\newcommand{\ww}{\varpi}
\newcommand{\bt}{\widehat{\otimes}}
\newcommand{\rh}{\bar\rho}
\newcommand{\ts}{\vartheta}
\newcommand{\HH}{\operatorname{Hom}}
\newcommand{\red}{\operatorname{red}}

\title[Potentially Crystalline Geometric Breuil--M\'ezard]{Geometric Breuil--M\'ezard Conjecture Proven\\ in Every Dimension for Potentially Crystalline Lifts\\ at Coprime Odd Primes}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25434124}{December 20, 2026}\textsuperscript{\normalfont 1} \textperiodcentered{} \href{https://mathpreprints.org/WEUNJ.PXCZB}{mathpreprints.org/WEUNJ.PXCZB}
\end{center}
\vspace{0.25\baselineskip}

\begin{abstract}
For every $n\ge1$, odd prime $p\nmid n$ (that is, $p\nmid 2n$), and finite extension $K/\mathbb Q_p$,
we prove the potentially crystalline geometric Breuil--M\'ezard conjecture
for $\GL_n$. Unique effective integral cycles on the reduced Emerton--Gee
stack give the special-fibre cycle of every regular labelled Hodge type
and every inertial type, including wild types, with no tameness,
small-weight, or genericity assumptions. This yields the framed
cycle and Hilbert--Samuel formulas for all residual representations,
including reducible ones.
The key external input is the potential diagonalizability theorem of
Dieulefait and Freitas (Theorem~1.1 of their December~19, 2026 preprint).
We deduce a fixed-level Serre weight criterion (at a level hyperspecial
away from $p$ except for an Iwahori subgroup at one auxiliary place) for
definite unitary groups over a totally real field of degree divisible by
four, with CM extension unramified at finite places and split above $p$,
assuming adequacy, cyclotomic avoidance, and a polarized cuspidal
automorphic lift unramified outside $p$ and potentially crystalline
above $p$, as specified in Section~\ref{sec:weights}.
For potentially semistable lifts we prove that the predicted virtual
cycle for each generic monodromy partition is effective and bounded
above by the actual cycle, identify the difference after taking a
product with an auxiliary cycle, and deduce nonnegativity for the
transferred weights of a central division algebra; general semistable
equality remains open.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/WEUNJ.PXCZB}{mathpreprints.org/WEUNJ.PXCZB} and \href{https://github.com/david44hello/paper_geometric-breuil-mezard-potentially-crystalline/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-20, 01:02 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25434124}{doi:10.5281/zenodo.25434124} (latest \href{https://doi.org/10.5281/zenodo.25434123}{25434123}) \textperiodcentered{} \href{https://github.com/david44hello/paper_geometric-breuil-mezard-potentially-crystalline/tree/v1}{GitHub v1}
\item \textbf{2026-12-20, 03:30 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25436735}{doi:10.5281/zenodo.25436735} \textperiodcentered{} \href{https://github.com/david44hello/paper_geometric-breuil-mezard-potentially-crystalline/tree/v2}{GitHub v2}
\item \textbf{2026-12-24, 14:12 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25603145}{doi:10.5281/zenodo.25603145} \textperiodcentered{} \href{https://github.com/david44hello/paper_geometric-breuil-mezard-potentially-crystalline/tree/v3}{GitHub v3}
\item \textbf{2026-12-27, 09:20 UTC} --- v4: \href{https://doi.org/10.5281/zenodo.25680276}{doi:10.5281/zenodo.25680276} (latest \href{https://doi.org/10.5281/zenodo.25434123}{25434123}) \textperiodcentered{} \href{https://github.com/david44hello/paper_geometric-breuil-mezard-potentially-crystalline/tree/v4}{GitHub v4}
\end{itemize}}
\footnotetext[2]{\raggedright\renewcommand{\UrlFont}{\rmfamily}\mathchardef\UrlBigBreakPenalty=10000 Lean source link (when available):\\\url{https://github.com/david44hello/paper_geometric-breuil-mezard-potentially-crystalline/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}

\begin{itemize}
\item We prove the potentially crystalline part of the geometric
Breuil--M\'ezard conjecture for arbitrary rank $n\ge1$ and arbitrary
ramification over any finite extension $K/\mathbb Q_p$, with $p\nmid 2n$.
This gives the cycle and Hilbert--Samuel formulas for all residual
representations, including reducible ones.
\item We obtain a local criterion for the weights of a residual automorphic
representation on a definite unitary group under the hypotheses of
Section~\ref{sec:weights}.
\item For nonzero monodromy we separate the predicted cycle of each
generic Jordan type from a complementary effective cycle. This yields a
criterion for equality and a test for the existence of automorphic
points of that type. General semistable equality remains open here.
\end{itemize}

Throughout, positivity of cycles means coefficientwise nonnegativity.
In particular a transferred weight can have zero cycle at a given
residual representation.

The global approach to Breuil--M\'ezard goes back to Kisin and
Gee--Kisin \cite{GK}. Emerton--Gee \cite[\S5]{EG14} and
Gee--Herzig--Savitt \cite[\S4]{GHS} explain how to recover local
multiplicities from a patched module with full support. The key issue
is to reach \emph{every} characteristic-zero component. In rank three,
Bartlett, Le Hung and Levin \cite[Theorems~7.5 and 7.9]{BLL} achieve this
for minimal regular weight and vary the inertial type, using a spanning
theorem of Dotto. Here Dieulefait and Freitas \cite[Theorem~1.1]{DF}
supply potential diagonalizability in every regular weight. We combine
this input with the prescribed-component theorem of Bellovin--Gee
\cite[Theorem~5.2.1]{BG}, retaining the original local fields.
Variation of the algebraic weight then gives an integral unitriangular
basis with trivial inertial type (Section~\ref{subsec:extraction},
following \cite[Lemma~3.3.5]{GHS}). This lets us keep all other $p$-adic
places fixed, even when their rings have several components or nonreduced
special fibres.

For the monodromy bound the issue is different. A virtual type isolates
one partition by subtraction. Subtraction need not preserve a lower
bound. We compute all the characteristic-zero ranks on the same set of
components, invert the multiplicity matrix there, and only then pass to
the special fibre.

\subsection{Statement and conventions}
Let $G_K$ be the absolute Galois group of $K$, $I_K$ its inertia group,
$k$ the residue field and $\Kc=\GL_n(\cO_K)$. Coefficients are taken
in sufficiently large finite extensions $E/\mathbb Q_p$, with integers
$\cO$, uniformizer $\ww$ and residue field $\kappaF$. We make finite
enlargements as necessary for each finite collection of data, or work
with geometric components and their fields of definition.
A Serre weight is an absolutely irreducible mod $p$ representation
$\sigma$ of $\GL_n(k)$, inflated to $\Kc$. These are all the simple
smooth mod $p$ representations of $\Kc$, since the reduction kernel is
pro-$p$.

Use \cite[\S\S1.9, 3.2]{GHS}, with geometric reciprocity and
$\HT(\epsilon)=+1$. For each embedding $\kappa:K\hookrightarrow E$
take $\lambda_{\kappa,1}\ge\cdots\ge\lambda_{\kappa,n}$ in $\mathbb Z$.
The labelled Hodge--Tate numbers are
$\lambda_{\kappa,i}+n-i$. Let $L_\lambda$ be a stable lattice in the
tensor product of the corresponding irreducible algebraic representations,
one for each embedding. Let $\tau$ be any finite-image inertial type
extending to the Weil group. Take the crystalline type $\ts_0(\tau)$
of \cite[Theorem~3.7]{CEGGPS}. It occurs with multiplicity one exactly
for the smooth irreducibles with this inertial restriction and $N=0$.
Put
\[
 m_\sigma(\lambda,\tau)=
 [\red(L_\lambda\otimes_{\cO}\ts_0(\tau)^\circ):\sigma],
\]
where a circle denotes a stable lattice and $\red$ is reduction in
the Grothendieck group. Semisimplified reduction is independent of lattices.

Write $\mathcal X_{\rm red}$ for the reduced Emerton--Gee stack of
rank $n$ representations of $G_K$ over $\overline{\mathbb F}_p$.
Let $Z^{\crys}_{\lambda,\tau}$ be the top cycle of the special fibre
of its potentially crystalline lifting stack with the indicated labelled
numbers and type. In this terminology the lifting stack is the closed
formal substack of the full Emerton--Gee stack of \cite[\S4.8]{EG23};
in the negative cyclotomic convention of \cite[\S\S1.12, 8.2]{EG23},
it corresponds to the labelled weights $-(\lambda_{\kappa,n+1-i}+i-1)$
(use the signs of the actual numbers when passing between conventions).
For a continuous residual representation $\rh$ let $R^\square_{\rh}$
be its framed lifting ring and $R^{\crys}_{\rh}(\lambda,\tau)$ the reduced
$\cO$-flat potentially crystalline quotient. We write $[A]_d$ or $[M]_d$
for the $d$-cycle of a ring or module of dimension at most $d$, with
coefficients the lengths at the dimension-$d$ primes. Put
$d=n^2+[K:\mathbb Q_p]n(n-1)/2$.

The following is the geometric form of \cite[Conjecture~3.2.4]{GHS}
in its positive cyclotomic normalization. We take the stack and the
passage to versal cycles from \cite[\S\S8.1, 8.3]{EG23}.

\begin{theorem}\label{thm:bm}
Suppose $p\nmid 2n$. There are unique effective integral cycles
$Z_\sigma$ on the geometric irreducible components of
$\mathcal X_{\rm red}$ such that for every $\lambda,\tau$
\begin{equation}\label{eq:stack}
 Z^{\crys}_{\lambda,\tau}
 =\sum_\sigma m_\sigma(\lambda,\tau) Z_\sigma .
\end{equation}
For every $\rh$, writing $Z_\sigma(\rh)$ for the framed pullback,
\begin{align}
 [R^{\crys}_{\rh}(\lambda,\tau)/\ww]_d
 &=\sum_\sigma m_\sigma(\lambda,\tau)Z_\sigma(\rh),\label{eq:framed}\\
 e(R^{\crys}_{\rh}(\lambda,\tau)/\ww)
 &=\sum_\sigma m_\sigma(\lambda,\tau)\mu_\sigma(\rh),
 \qquad \mu_\sigma(\rh)=e(Z_\sigma(\rh)).\label{eq:numerical}
\end{align}
Here $e$ denotes Hilbert--Samuel multiplicity at the closed point,
extended linearly to cycles. Zero rings contribute zero.
\end{theorem}

\paragraph{Comparison of normalizations.}
When using \cite[\S1.8 and the discussion before Theorem~4.1]{CEGGPS},
apply that construction to $s=\rho(1-n)$ with $\HT(\epsilon)=-1$.
The numbers for $s$ are $-\lambda_{\kappa,i}+i-1$, or equivalently
$\xi_{\kappa,j}+n-j$ with $\xi_\kappa=-w_0\lambda_\kappa$ and $w_0$
the reversal. Its algebraic test representation is the dual of highest
weight $\xi$, hence has highest weight $\lambda$. The twist has trivial
Weil--Deligne inertia and preserves the Jordan blocks of $N$.
Twisting lifts gives isomorphisms of framed rings, including the
corresponding reduced flat quotients. Thus the test factor is
$L_\lambda[1/p]\otimes\ts_0(\tau)$, while the automorphic coefficient
is its dual. We use \cite[\S\S8.1, 8.3]{EG23} for the geometry with these
labels. In the negative convention on the \emph{same} $\rho$, the
descending Hodge tuple is the negative of the reversed positive tuple.
For example in rank one over $\mathbb Q_p$, weight one with trivial
inertia and weight zero with the Teichm\"uller lift of cyclotomic
inertia both reduce to the character $u\mapsto\bar u$ on units.

More explicitly, in the negative convention for $s$ the cycle indexed
by the \emph{test} weight $\sigma$ is the transport of $Z_\sigma$
under $\rh\mapsto\rh(1-n)$. If instead the index is the automorphic
coefficient $\sigma^\vee$, this same transported cycle is indexed by
$\sigma^\vee$. Equivalently one can use $s=\rho^\vee$ with negative
sign. Its highest weight parameter is then $\lambda$ and its inertia
is $\tau^\vee$. The test is $L_\lambda^\vee$ times the dual of
$\ts_0(\tau)$, a type for $\tau^\vee$ by contragredience. The new test
label $\sigma^\vee$ carries the pushforward of $Z_\sigma$ under duality.
These translations specify both factors of the type. A bare change
of Hodge--Tate sign with the same coefficient recipe would not suffice.

\section{Automorphic points with prescribed components}\label{sec:global}

We use the Galois normalization of \cite[\S1.8]{CEGGPS} in this section.
Write $\epsilon$ for the cyclotomic character, of Hodge--Tate weight $-1$
in this convention. For a CM field $F$ with maximal totally real subfield
$F^+$ set
\[
  \delta=\delta_{F/F^+},\qquad \mu=\epsilon^{1-n}\delta^n .
\]
In the notation of \cite[\S5.1]{EG14}, write $\nu$ for the multiplier on
$\mathcal G_n$ and $r_C$ for the $\mathrm{GL}_n$ projection over $G_F$ of
a representation $r$ of $G_{F^+}$ whose inverse image of the identity
component is $G_F$. Use the same convention for reductions. Throughout,
$p\nmid 2n$. Coefficient fields may be enlarged by finite extensions.

\begin{lemma}[Split globalization]\label{lem:globalization}
Given a continuous $\bar s:G_K\to\mathrm{GL}_n(\overline{\mathbb F}_p)$,
one can choose $F$ and $\bar r:G_{F^+}\to\mathcal G_n(\overline{\mathbb F}_p)$
as above with the following properties.
\begin{enumerate}
\item $4\mid[F^+:\mathbb Q]$, $F/F^+$ is unramified at finite places,
and every $v\mid p$ of $F^+$ splits. At a chosen $\tilde v\mid v$,
$F_{\tilde v}\simeq K$ and $\bar r_C|_{G_{F_{\tilde v}}}\simeq\bar s$.
\item $\bar r$ is unramified outside $p$ with multiplier $\bar\mu$.
We may arrange that
\[
  \bar r_C(G_{F(\zeta_p)})=\bar r_C(G_F)=\mathrm{GL}_n(k_0)
\]
for a finite field $k_0$ of size greater than $3n$, with adequate image
and $\zeta_p\notin F$.
\item There is a lift $r^0$ of $\bar r$ of multiplier $\mu$,
unramified outside $p$, which is potentially diagonalizably automorphic
in the sense of \cite[\S2.1]{BLGGT}.
\end{enumerate}
\end{lemma}

\begin{proof}
The regular potentially diagonalizable crystalline lift in
\cite[Theorem~6.4.4]{EG23} supplies exactly the local hypothesis
\cite[Conjecture~A.3]{EG14}. Use the construction of
\cite[Proposition~A.2, Lemma~A.5, Proposition~A.6 and Corollary~A.7]{EG14},
as in \cite[\S2.1]{CEGGPS}. We recall which data to keep.
In Proposition~A.2 the image over the cyclotomic field in the
$\mathrm{GL}_n$ projection is already the full group over a sufficiently
large finite field. Lemma~A.5 supplies a lift of multiplier
$\epsilon^{1-n}\delta^n$, unramified outside $p$ and regular potentially
diagonalizable above $p$. Proposition~A.6 makes its restriction automorphic
over a CM extension split completely at the places above $p$, disjoint
from the composite of the residual field and the cyclotomic field over
the initial CM field. Thus the local fields, the residual image over
the cyclotomic field, and cyclotomic avoidance persist. The assertion
about the image over the initial CM field itself uses the choice of
coefficient field in Proposition~A.2, as explained in
\cite[\S2.1]{CEGGPS}. The projection of $r^0$ to the component group
of $\mathcal G_n$ (distinct from the multiplier $\mu$, which loses the
quadratic character when $n$ is even) detects $F/F^+$ and gives the
unramified assertion for $F/F^+$ away from $p$.

If necessary, enlarge the totally real field by successive quadratic
extensions split above $p$ and disjoint from the CM field together
with its residual and cyclotomic extensions. At each step one can require
ramification at a fresh unramified finite prime and positivity at every
real place by weak approximation. This arranges the degree condition.
Cyclic base change preserves cuspidality here: the residual restriction
remains absolutely irreducible, ruling out induction from the quadratic
extension. Equivalently, the base change of a cuspidal representation
which splits into an isobaric sum would give a reducible restricted
Galois representation. Here we use the globalization of
\cite[Appendix~A]{EG14} in its stated prime range $p\nmid 2n$; for the
adequate-image version of the automorphy lifting step in the last
paragraph of its Proposition~A.6 see \cite[Theorem~1]{DG}, and for
polarized descent see \cite[Lemmas~2.2.2 and 2.2.4]{BLGGT}.

To check the polarization, start with automorphy of the projection
$r_C^0$ alone. Its extension to $\mathcal G_n$ gives
$(r_C^0)^c\simeq(r_C^0)^\vee\epsilon^{1-n}$, where $c$ is complex
conjugation. At almost all places \cite[Theorem~2.1.1(2)]{BLGGT}
therefore identifies the conjugate and contragredient local factors.
Strong multiplicity one gives conjugate self-duality. We may now take
the polarizing character to be $\delta^n$, trivial on norms with the
required archimedean sign. Its corresponding multiplier is exactly
$\mu$ by \cite[\S2.1]{BLGGT}. Local-global compatibility
\cite[Theorem~1.1]{Car} (and local class field theory in rank one) gives
zero monodromy above $p$, hence level potentially prime to $p$.
This gives the asserted seed.
\end{proof}

\begin{lemma}[Prescribed components]\label{lem:prescribe}
Suppose $F,\bar r$ satisfy the splitting, degree, multiplier and
ramification conditions of Lemma~\ref{lem:globalization}, and the seed
in part~(3) exists. It suffices for the image hypothesis that
$\zeta_p\notin F$ and $\bar r_C|_{G_{F(\zeta_p)}}$ be absolutely
irreducible with adequate image. The chosen local fields and residual
representations may vary with $v$.
At each $v\mid p$ choose any geometric irreducible component of the
generic fibre of a framed potentially crystalline lifting ring for
$\bar r_C|_{G_{F_{\tilde v}}}$ of regular Hodge type and specified
inertial type. Then there is a lift $r$ of $\bar r$ of multiplier $\mu$,
unramified outside $p$, realizing all these choices simultaneously.
Its projection $r_C$ comes from a regular algebraic conjugate self-dual
cuspidal representation $\Pi$ of $\mathrm{GL}_n(\mathbb A_F)$ unramified
away from $p$.
\end{lemma}

\begin{proof}
Apply \cite[Theorem~5.2.1]{BG} with $F'=F$ and $S$ the places above $p$
and the infinite places. Indeed $\mu$ is de Rham and
$\mu(c_v)=(-1)^{1-n}(-1)^n=-1$ at every real place. This is precisely
the discrete series and odd condition of \cite[\S5.1]{BG}. At a split
place that section identifies the fixed-multiplier polarized framed
deformation problem with the full framed problem on the chosen side.
In particular the choice on one side imposes no determinant restriction
there. After enlarging coefficients to define the chosen components,
use their reduced flat closures. The zero-monodromy locus is closed by
\cite[Corollary~2.7.7]{Kis}. When nonempty it has the same pure dimension
as the potentially semistable generic fibre by
\cite[Theorems~3.3.4 and 3.3.8]{Kis}. Thus each of its components is
a component of that fibre, as in the paragraph before
\cite[Theorem~3.3.8 in the linked preprint]{BG}. Every chosen component
is potentially diagonalizable by \cite[Theorem~1.1]{DF}. No extension
of the prescribed local field is made in the lifting conclusion.

The seed supplies the required automorphic lift with exactly this
multiplier. Conclusion~(3) of \cite[Theorem~5.2.1]{BG} gives automorphy
over $F$ itself. The polarizing character is again $\delta^n$, trivial
after composition with the norm from $F$. This gives conjugate
self-duality, and \cite[Theorem~2.1.1(2)]{BLGGT} gives unramifiedness
of $\Pi$ away from $p$.
\end{proof}

\begin{lemma}[The ordered auxiliary localization]\label{lem:ordered}
Use Lemma~\ref{lem:globalization} and the definite unitary group
quasi-split at all finite places of \cite[\S2.3]{CEGGPS}.
There is a single choice of its auxiliary place $v_1\nmid p$ and
ordering of residual Frobenius eigenvalues for which every tuple in
Lemma~\ref{lem:prescribe} occurs at the resulting localized level.
The contribution of the associated $\Pi$ with its specified types
and ordering has dimension one in characteristic zero.
\end{lemma}

\begin{proof}
Take $v_1$ split in $F$ with $q=\mathrm N v_1\not\equiv1\bmod p$.
Require that at a chosen $\tilde v_1$ the residual geometric
Frobenius have distinct eigenvalues $\delta_1,\ldots,\delta_n$
with no ratio $q^{\pm1}$ modulo $p$. Indeed, fix a nontrivial element
of $\mathrm{Gal}(F(\zeta_p)/F)$, fixing the residue of $q$. By
Lemma~\ref{lem:globalization}(2) one can prescribe the matrix in the
$\mathrm{GL}_n$ projection independently. Each previously chosen
entry excludes at most three elements of $k_0^\times$, so a diagonal
matrix with the required entries exists. Apply Chebotarev to these
joint data over $F^+$, using a normal closure and a choice of place
above $v_1$. Use the upper Iwahori at $v_1$, hyperspecial level away
from $p,v_1$, and the coefficient spaces at $p$ of
\cite[\S2.3]{CEGGPS}. The auxiliary lifting ring is formally smooth
and all its lifts are unramified by \cite[Lemma~2.5]{CEGGPS}.

Take $\Pi$ from Lemma~\ref{lem:prescribe}. By
\cite[Corollaire~5.3 and Th\'eor\`emes~5.4, 5.9]{Lab} it descends
to this definite group with the indicated split local factors and
spherical vectors at the finite inert places. To see the spherical
condition explicitly, use the trace identity of
\cite[Theorems~4.2 and 5.1, proof of Theorem~5.4]{Lab} after separation
of the cuspidal base change $\Pi$. Here $[F^+:\mathbb Q]>1$.
At every inert finite place take the hyperspecial idempotent. Its
unramified transfer has nonzero twisted trace on the spherical line
of $\Pi$, since the intertwiner preserves that line and is invertible.
With the cohomological function at infinity and nonzero local traces
at the split places, the right side is nonzero. Thus some summand on the
unitary side survives all the hyperspecial projections. This gives
the spherical descent to which the multiplicity-one assertion applies.
The sign hypothesis $(*)$ holds by compactness at infinity, and the
definite group is anisotropic modulo centre. At infinity the
cohomological coefficient contributes as in \cite[Lemma~7.1.6]{EGH}.
More explicitly, for local weights $\xi_{\kappa,i}+n-i$ in the
negative cyclotomic convention, the algebraic factor of the test
representation is $L_\xi^\vee$, and the smooth factor is
$\sigma(\tau)$ for inertial type $\tau$. This follows from
\cite[\S4, before Theorem~4.1]{CEGGPS} and \cite[Theorem~1.1]{Car}, with
local class field theory in rank one. The automorphic coefficient is the
dual of the test representation. The smooth multiplicity is one by
\cite[Theorem~3.7]{CEGGPS}. This argument uses zero monodromy,
with no tameness assumption.

For clarity, let $\alpha_i$ be the geometric Frobenius eigenvalues of
$r_C$ at $\tilde v_1$, indexed so that $\alpha_i$ reduces to $\delta_i$.
The unramified local factor is an irreducible normalized principal
series: the excluded ratios rule out reducibility. For any permutation
$w$ the eigenvalues of the operators $T_{\tilde v_1}^{(j)}$ in
\cite[\S2.3]{CEGGPS} on the corresponding Iwahori line are
\[
    q^{j(1-j)/2}\prod_{i=1}^{j}\alpha_{w(i)},\qquad 1\le j\le n .
\]
Indeed, in the induction ordered by $w$, evaluation at the identity
gives a simultaneous eigenfunctional. Write $I$ for the upper Iwahori
and $t_j$ for the diagonal with a uniformizer in the first $j$ positions
and ones elsewhere. Then
\[
 I t_j I=\coprod_X
 \begin{pmatrix}1_j&X\\0&1_{n-j}\end{pmatrix}t_j I ,
\]
where $X$ runs through lifts of the $j$ by $n-j$ matrices over the
residue field. Indeed $I\cap t_j I t_j^{-1}$ is cut out in $I$ by
vanishing of the upper right block modulo the uniformizer.
The number of cosets is $q^{j(n-j)}$. Normalized
induction contributes $q^{-j(n-j)/2}$, and the first $j$ inducing
characters on the uniformizer give
$q^{j(1-n)/2}\prod_{i\le j}\alpha_{w(i)}$ by local compatibility.
All orderings give the same principal series. The $n!$ tuples are
distinct even after reduction, since successive products recover
the individual entries. Hence the eigenfunctionals form a basis
of the dual of the $n!$-dimensional Iwahori invariants, by Bruhat
decomposition. Localizing at the ordering fixed above retains exactly
one line. The Hecke eigenvalues away from $p,v_1$ have the prescribed
reduction by construction, so the resulting eigensystem lies in the
localization used in \cite[\S2.3]{CEGGPS}.
\end{proof}

\section{The crystalline cycle calculation}\label{sec:cycles}

\subsection{Products and specialization}
We record the facts about completed tensor products used below.
Work with complete local Noetherian algebras with the given finite
residue field. Given finitely many reduced flat $\cO$-algebras of this
kind we can enlarge $E$ so that all their component quotients are
geometrically integral with respect to finite extensions of coefficients.
We may do the same for the reduced special fibres. Indeed the normalization
of a component domain is finite by excellence, and is local by completeness.
Let $C$ be a flat component domain and $\widetilde C$ its normalization.
The relative algebraic closure of $E$ in $\operatorname{Frac} C$
is contained in $\widetilde C[1/p]$ by normality. As a field it
injects into the residue field of any maximal ideal there. That residue
field is finite over $E$ by finiteness over $C[1/p]$ and
\cite[Lemma~3.3(1)]{BLGHT}. In the special-fibre case the constant
field embeds in the finite residue field of the normalization itself.
Choose a finite normal extension splitting the finitely many fields
of constants. The resulting fraction-field factors are geometrically
integral by separability and relative algebraic closure. Taking flat
closures gives the assertion over $\cO$. One may first do this in characteristic
zero and then extend the residue field. The special fibre after coefficient
extension is the residue-field base change of the old one.

For such flat factors, the components of the completed product over
$\cO$ are exactly the tuples of components, by \cite[Lemma~3.3]{BLGHT}.
Their relative dimensions add. We use the same assertion for products
over $\kappaF$ after splitting. The maps from either component ring to
the product component are faithfully flat, by flatness of the completed
product over each factor and locality. In characteristic zero the reduced
rings occurring here have reduced product after inverting $p$
\cite[Corollary~A.2]{CEGGPS}. Flatness then gives reducedness over $\cO$.
These assertions include added formal power series variables.

For equidimensional factors on the special fibre, the product of cycles
is defined on prime cycles by taking the top cycle of the completed
product. We use the two identities
\begin{align}
 [A\bt_{\kappaF}B]_{a+b}&=[A]_a\times[B]_b,\label{eq:product}\\
 [M/\ww M]_h&=\sum_D \operatorname{rank}_D(M)\,[\cO(D)/\ww]_h .
 \label{eq:special}
\end{align}
Here $a,b$ are the respective dimensions. In the second line $M$ is
a finite $\ww$-torsion-free module on a reduced flat ring of pure
dimension $h+1$, $D$ runs through its irreducible components, and
$\cO(D)$ denotes the component quotient. These are
\cite[Lemma~2.2.14 and Proposition~2.2.13]{EG14}.
Multiplication by a nonzero effective cycle in an independent factor
reflects effectivity and is injective. Indeed, fixing any component of
the second cycle with coefficient $b'>0$, the coefficient at its product
with a component of the first cycle is $b'$ times the original coefficient.
We always work after the indicated splitting, which is harmless since
extension of the residue field detects equalities and signs of cycles.

\subsection{One free local variable}
Fix $\rh$ and put $\bar s=\rh(1-n)$. Use
Lemma~\ref{lem:globalization} for $\bar s$, and designate one place
$v_0\mid p$ of $F^+$. At every other place over $p$ fix the weight and
inertial type of a regular potentially diagonalizable potentially
crystalline lift of $\bar s$, as in \cite[\S2.3]{CEGGPS}. Take, for
instance, the crystalline lift in \cite[Theorem~6.4.4]{EG23}. Use
Lemma~\ref{lem:ordered} at the auxiliary place. In the choice of
Taylor--Wiles primes one can use the corrected
\cite[Proposition~7.1]{Thorne}. Here $\zeta_p\notin F$, the image
is adequate, and the set of framed places is the whole finite set
of the initial deformation problem. Put
\[
 R_\infty=R^\square_{\bar s}\bt_{\cO} A,\qquad
 A=\left(\mathop{\widehat{\bigotimes}}_{v\mid p,\ v\ne v_0,\ \cO}
       R_v^{\rm fix}\right)\bt_{\cO}R^\square_{\tilde v_1}
                 [[x_1,\ldots,x_g]] .
\]
Here $R_v^{\rm fix}$ is the full fixed-type potentially crystalline ring.
We use $R_\infty$ as an ambient ring. In
\cite[\S\S2.4--2.8]{CEGGPS} the unrestricted local factor is replaced
by its maximal reduced $\cO$-flat quotient. We view the patched modules
as modules on our ambient ring by restriction of scalars along that
surjection. Every reduced flat type quotient below factors through it.
The auxiliary framed ring is formally smooth. In particular $A$ is nonzero,
reduced and flat, its generic fibre is regular and its special fibre
has pure dimension $a$, say. Identify the first factor with the framed
ring of $\rh$ by the twist above. Set $h=d+a$, $A_0=A/\ww$, and
\[
 j(C)=C\times[A_0]_a .
\]
This maps $d$-cycles on the framed special fibre to $h$-cycles on
$\Sp(R_\infty/\ww)$. In particular $j$ reflects signs.

Here are the patching properties we need. With the notation of
\cite[Proposition~2.10, Corollary~2.11 and Lemma~4.14]{CEGGPS}, let
$M_\infty$ be the patched module and $S_\infty$ the regular patching
power series ring of dimension $h+1$ with augmentation ideal
$\mathfrak a$ over $\cO$. For a finite $\cO$-module $V$ with continuous
$\Kc$-action put
\[
 \M(V)=M_\infty^{\rm right}\bt_{\cO[[\Kc]]} V,\qquad
 m\cdot k=k^{-1}m .
\]
This is the covariant convention. For lattices it agrees with the
dual-Hom construction there, as one sees by finite-level duality
modulo $\ww^j$ and passage to the inverse limit. Because $M_\infty$
is a finite projective $S_\infty[[\Kc]]$-module, $\M$ is exact and
commutes with reduction. Indeed it is a summand of a finite sum of
$S_\infty\bt_{\cO}V$. In particular the values on lattices are finite
free over $S_\infty$, and the values on weights are finite free over
$S_\infty/\ww$. The $S_\infty$-action factors through $R_\infty$.
The dimension assertion is the dimension calculation of
\cite[proof of Lemma~4.18]{CEGGPS}. Thus nonzero values on weights
have dimension $h$, since the image algebra acting on such a module
is finite over $S_\infty/\ww$ and contains it faithfully.

\begin{proposition}\label{prop:patch}
For $T=L_\lambda\otimes\ts_0(\tau)^\circ$ one has
\begin{equation}\label{eq:patch}
 [\M(T/\ww)]_h=j([R^{\crys}_{\rh}(\lambda,\tau)/\ww]_d).
\end{equation}
\end{proposition}
\begin{proof}
Write $B=R^{\crys}_{\rh}(\lambda,\tau)\bt_{\cO}A$.
By \cite[Lemmas~4.17--4.18]{CEGGPS}, $\M(T)$ is a module on
$B$, with support a union of components, locally free of rank one
on its support after inverting $p$. In that reference $B$ is the
\emph{primed} ring. The unprimed ring is its quotient acting faithfully.
If $B=0$ the assertion follows at once.

To see that every component occurs, choose a component at $v_0$ and
one at each other place over $p$. The remaining factors have a single
component. Lemmas~\ref{lem:prescribe} and~\ref{lem:ordered} give a
characteristic-zero automorphic eigenform at the fixed localized level
with precisely these component conditions. Components are unchanged by
the choices of compatible residual framings
\cite[\S1.4, observation (1) after the definition of connection]{BLGGT}.
The type at $v_0$ is tested on the dual
coefficient $T^\vee$. The form therefore gives a point in the support of
$(\M(T)/\mathfrak a)[1/p]$ by the argument of
\cite[proof of Corollary~5.4]{CEGGPS}. Only the type and the existence of
the automorphic point are needed here, independently of the genericity
hypothesis in that corollary's Banach-space conclusion.

For precision, this detects the whole tuple, even though
\cite[Corollary~2.11]{CEGGPS} singles out one place in its statement.
In the finite patching data of \cite[\S2.8, pp.~27--28]{CEGGPS} the map
$\phi:R_\infty\to R_{\mathcal S}^{\rm univ}/\mathfrak d_N$ is a map of
$R^{\rm loc}$-algebras and is surjective (also after precomposition
with the ambient surjection),
and the augmentation comparison $\psi$ is
compatible with $\phi$. Taking limits gives the comparison over every
factor of $R^{\rm loc}$ with the action through the global deformation
ring. In particular the limit map to the global ring is surjective,
by compactness and the compatible surjections modulo $\mathfrak d_N$.
Evaluating at $T$ commutes with augmentation by the tensor
description. After inverting $p$ its dual gives the algebraic automorphic
forms with coefficient $T^\vee$ at $v_0$ and the fixed coefficients
elsewhere. Thus the eigenform yields the specified tuple, up to the
irrelevant framing choices. The generic fibre of $B$ is regular, so
this point lies on a unique component. Varying the tuple proves full
support. Equations~\eqref{eq:special} and~\eqref{eq:product} now give
\eqref{eq:patch}.
\end{proof}

\subsection{Extraction over the integers}\label{subsec:extraction}
For each Serre weight $\sigma_b$ choose an algebraic lift $\lambda_b$
as in \cite[Example~3.3.3]{GHS}. At one lift of each residue embedding
use the corresponding restricted highest weight, and put zero at the
other lifts. The matrix
$D_{b,c}=[\red L_{\lambda_b}:\sigma_c]$ is unitriangular in an ordering
by \cite[Definition~3.3.4 and Lemma~3.3.5]{GHS}. In particular it has
integral inverse. At trivial inertia the crystalline smooth type is
trivial. Define, for each $c$,
\[
 C_c(\rh)=\sum_b (D^{-1})_{c,b}
             [R^{\crys}_{\rh}(\lambda_b,1)/\ww]_d .
\]
Take a single construction for this finite list and any one further
pair $(\lambda,\tau)$. By exactness and Proposition~\ref{prop:patch},
\[
 j(C_c(\rh))=[\M(\sigma_c)]_h,\qquad
 j([R^{\crys}_{\rh}(\lambda,\tau)/\ww]_d)
 =\sum_c m_{\sigma_c}(\lambda,\tau)[\M(\sigma_c)]_h .
\]
The first equality proves effectivity since $j$ reflects signs. The
second proves the framed formula since $j$ is injective. This argument
works with a finite coefficient field for each calculation. The
displayed definition of $C_c$ uses only the fixed basis and commutes
with coefficient extension by base change for the lifting rings
\cite[\S1.12]{EG23}. In particular the cycles are independent of the
chosen globalization.

\begin{proof}[Proof of Theorem~\ref{thm:bm}]
Use the same inverse matrix on the stack cycles, defining
$Z_{\sigma_c}=\sum_b(D^{-1})_{c,b} Z^{\crys}_{\lambda_b,1}$.
Their framed pullbacks are $C_c(\rh)$ by
\cite[Proposition~4.8.10, Theorem~4.8.12 and (8.1.5)]{EG23}.
Fix a geometric component. Its complement of the other components
contains a nonempty open substack smooth over $\overline{\mathbb F}_p$.
Indeed one can test this on a smooth atlas of the reduced stack, using
generic smoothness of reduced schemes of finite type over a perfect field.
Choose a geometric point of this open substack by taking an
$\overline{\mathbb F}_p$-point of the atlas. Its image is a
\emph{finite-type} point of the stack, with corresponding representation
defined over a finite extension of the residue field. We enlarge the
coefficients accordingly. We do not require the image to be closed on the
stack, which would require semisimplicity by
\cite[Theorem~6.6.3(1)--(2)]{EG23}. The framed calculation holds for
every residual representation.

At this point the framed pullback of the chosen reduced component
is smooth in the formal sense and has multiplicity one. All other
components have zero pullback, as in the coefficient test of
\cite[\S8.3, (8.3.6) and Remark~8.3.7]{EG23}.
Testing in this way proves effectivity and
\eqref{eq:stack} coefficient by coefficient. The integral inverse forces
uniqueness. Formula~\eqref{eq:numerical} follows from
\eqref{eq:framed} by the associativity formula for multiplicities.
\end{proof}

Write $\cyc_{\rh}$ for the additive map from the Grothendieck group
of mod $p$ representations of $\Kc$ sending $\sigma$ to $Z_\sigma(\rh)$.
In particular
\begin{equation}\label{eq:any}
 [\M(V)]_h=j(\cyc_{\rh}([V]))
\end{equation}
for every finite-dimensional mod $p$ representation $V$.

\section{Weights at a fixed definite unitary level}\label{sec:weights}

We give a global consequence in the setting of
\cite[\S\S5.1--5.5]{EG14}.  The local theorem allows us to use only
crystalline lifts of algebraic weights in this application.

Let $p\nmid 2n$.  Let $F/F^+$ be a CM extension unramified at every
finite place, with $4\mid [F^+:\mathbb Q]$.  Suppose that every place in
$S_p=\{v\mid p\}$ of $F^+$ splits in $F$, and choose $\tilde v$ above
each such $v$.  Write $K_v=F_{\tilde v}$ and let $k_v$ be its residue field.
Use the definite unitary group $G$ of \cite[\S5.2]{EG14}, quasi-split at
all finite places, with the identifications at split places specified there.
Write $\epsilon$ for the cyclotomic character and $\delta_{F/F^+}$
for the quadratic character of $F/F^+$.

Let $\bar r:G_{F^+}\to\mathcal G_n(\mathbb F)$ be unramified away from
$p$, with inverse image of the identity component equal to $G_F$ and
multiplier the reduction of $\mu=\epsilon^{1-n}\delta_{F/F^+}^{\,n}$.
Write $\bar r_C$ for its $\mathrm{GL}_n$ coordinate on $G_F$.  Suppose
that $\bar r_C|_{G_{F(\zeta_p)}}$ is absolutely irreducible with adequate
image and that $\zeta_p\notin F^{\ker(\operatorname{ad}\bar r_C)}$.
Assume a polarized automorphic lift of $\bar r$ of multiplier $\mu$
coming from a regular algebraic conjugate self-dual cuspidal
representation of $\mathrm{GL}_n(\mathbb A_F)$ unramified outside $p$
and with potentially crystalline Galois representations at $p$.
This supplies the seed for Lemma~\ref{lem:prescribe} since
$\mu(c)=-1$ at every complex conjugation, and potential diagonalizability
follows from \cite[Theorem~1.1]{DF}.

Choose a place $v_1\nmid p$ split in $F$, with $Nv_1\not\equiv1\bmod p$
and $\bar r_C(\operatorname{Frob}_{\tilde v_1})$ scalar.  This is
possible by the cyclotomic assumption and Chebotarev.  (Note that this
auxiliary level differs from the ordered localization with distinct
residual eigenvalues in Sections~\ref{sec:global}--\ref{sec:cycles}:
here we follow \cite[\S5.3]{EG14} with scalar residual Frobenius and
retain the full $n!$-dimensional space of Iwahori invariants.)  Take the
level $U$ of \cite[\S5.3]{EG14}, hyperspecial except for the Iwahori at
$v_1$.  Let $\mathfrak m$ be the ideal of the abstract Hecke algebra away
from $S_p\cup\{v_1\}$ defined by $\bar r_C$ as in
\cite[Definition~5.3.1]{EG14}.
For a coefficient module $V$ of $\prod_{v\mid p}\mathrm{GL}_n(\mathcal O_{K_v})$,
$S(U,V)$ consists of functions on $G(F^+)\backslash G(\mathbb A_{F^+}^{\infty})$
with $f(gu)=u_p^{-1}f(g)$ for $u\in U$.

\begin{corollary}\label{cor:weights}
Put $\bar\rho_v=(\bar r_C|_{G_{K_v}})(n-1)$ in the convention
$\mathrm{HT}(\epsilon)=1$.  For a tuple of Serre weights $\sigma_v$ of
$\mathrm{GL}_n(k_v)$, one has
\[
 S\Bigl(U,\mathop{\boxtimes}_{v\mid p}\sigma_v^\vee\Bigr)_{\mathfrak m}
 \ne 0
 \quad\Longleftrightarrow\quad
 \bar\rho_v\in\operatorname{Supp} Z_{\sigma_v}
 \quad\text{for all }v\mid p .
\]
Here the local cycles are those for the respective fields $K_v$.
\end{corollary}

\begin{proof}
Enlarge the coefficient field as necessary for the finitely many weights
below.  Index the Serre weights at $v$ by $a_v$, writing them as
$\sigma_{a_v}$.  For each $b_v$ choose an algebraic lift
$\lambda_{b_v}$ of $\sigma_{b_v}$ as in
\cite[Example~3.3.3]{GHS}, and write $L_{b_v}$ for its lattice.
The matrix
\[
 d^{(v)}_{b_v,a_v}=[L_{b_v}\otimes\mathbb F:\sigma_{a_v}]
\]
is unitriangular in an ordering by \cite[Definition~3.3.4 and
Lemma~3.3.5]{GHS}.  Use the coefficient lattice
$L_b=\boxtimes_{v\mid p}L_{b_v}^{\vee}$ in $S$.  In the global convention
$\mathrm{HT}(\epsilon)=-1$ its highest weight at $v$ is
$-w_0\lambda_{b_v}$, where $w_0$ reverses the coordinates.  Indeed,
twisting a lift of $\bar\rho_v$ by $1-n$ and reversing the Hodge--Tate
sign sends the labelled numbers $\lambda_{b_v,j}+n-j$ to
$-\lambda_{b_v,j}+j-1$.  These are precisely the labelled numbers
for $-w_0\lambda_{b_v}$ in reverse order at each embedding.
Write $R_{v,b_v}$ for the framed crystalline lifting ring of
$\bar r_C|_{G_{K_v}}$ with these numbers.  Twisting identifies it with
the local ring for $\bar\rho_v$ of weight $\lambda_{b_v}$ and trivial
inertial type.

For every tuple of geometric generic components of the $R_{v,b_v}$,
Lemma~\ref{lem:prescribe} supplies an automorphic lift meeting the tuple.
The corresponding cuspidal representation is conjugate self-dual since
$\mu|_{G_F}=\epsilon^{1-n}$.  It is unramified at $p$ by local-global
compatibility \cite[Theorem~1.1]{Car} (and local class field theory for
$n=1$), as the prescribed lifts are crystalline.  By definite
unitary descent \cite[Th\'eor\`emes~5.4 and 5.9]{Lab}, using spherical
test functions at the inert finite places, and the coefficient
identification \cite[Lemma~7.1.6]{EGH}, it contributes to
$S(U,L_b)_{\mathfrak m}[1/p]$.  Here compactness at infinity gives
hypothesis $(*)$ of \cite[\S5]{Lab}, and the unitary group is quasi-split
at all finite places.  In particular the seed itself supplies an
automorphic Hecke ideal by the same descent with its own types
\cite[Theorem~3.7]{CEGGPS}.
The auxiliary lifting ring at $v_1$ is formally smooth
\cite[\S5.3]{EG14}.  Thus the support condition of
\cite[Lemma~5.5.1(1)]{EG14} holds.  If a local ring is zero, the condition
is vacuous and the characteristic-zero space vanishes by
\cite[Proposition~5.3.2]{EG14}.

Apply the filtered patching construction of \cite[\S5.5]{EG14}
simultaneously to these finitely many tuples, with the same corrected
prime selection \cite[Proposition~7.1]{Thorne}. We recall precisely the
part of the construction used here.  The auxiliary primes and framing
variables depend on the residual global problem. At each $v\mid p$
the maps to the framed global rings come from the same unrestricted
local framed ring, with the same framings across the finite family.
For the coefficient $L_b$ the action factors through the corresponding
crystalline quotient. Its relative dimension when nonzero is
$n^2+[K_v:\mathbb Q_p]n(n-1)/2$, and
$\sum_{v\mid p}[K_v:\mathbb Q_p]=[F^+:\mathbb Q]$.
Thus the dimension calculation and the patching up to
\cite[Lemma~5.5.1]{EG14} apply with the separate local restrictions
at the different places.  The subsequent specialization in
\cite[Theorem~5.5.2]{EG14} to copies of one local problem is unnecessary.

For each $a$ there is a common patched graded piece $M_\infty^a$
for the constituent $\boxtimes_v\sigma_{a_v}^\vee$, independent of $b$
and of the occurrence in the filtration.  It is finite free over
$S_\infty/\varpi$ for the patching power series ring $S_\infty$, where
$\varpi$ is a coefficient uniformizer (as in \cite[p.~17]{GK}; freeness
holds over the reduced coefficient power series ring $S_\infty/\varpi$,
since the filtration is taken after reduction and the graded pieces are
killed by $\varpi$). The quotient of $M_\infty^a$ by the augmentation
ideal is $S(U,\boxtimes_v\sigma_{a_v}^\vee)_{\mathfrak m}$ by the
filtration compatibility in \cite[\S5.5]{EG14} and exactness at this
sufficiently small level.  Hence its Hilbert--Samuel multiplicity $e_a$
in the common ambient special fibre, taken in the patching dimension,
is positive precisely when that space is nonzero.  Indeed, a nonzero
piece has full dimension by freeness, and Nakayama detects its
nonvanishing after augmentation.

Put $D_{b,a}=\prod_v d^{(v)}_{b_v,a_v}$ and write
$\mu_{a_v}(\bar\rho_v)$ for the Hilbert--Samuel multiplicity of the
pullback of $Z_{\sigma_{a_v}}$ to the framed ring.  By
\cite[Lemma~5.5.1(4) and the proof of Theorem~5.5.2]{EG14} and the
local multiplicity formula,
\[
 \sum_a D_{b,a}e_a
 = n!\prod_{v\mid p}e(R_{v,b_v}/\varpi)
 = n!\sum_a D_{b,a}\prod_{v\mid p}\mu_{a_v}(\bar\rho_v).
\]
In the first equality the formal variables and auxiliary smooth factor
have multiplicity one.  The factor $n!$ is the dimension of the Iwahori
invariants at $v_1$ in characteristic zero. Indeed, every ratio of
lifted Frobenius eigenvalues reduces to one, so none can be
$(Nv_1)^{\pm1}$. Thus the unramified principal series is irreducible
and the full Iwahori space has dimension $n!$.
Since $D$ is a tensor
product of unimodular matrices, this identity of integers gives
$e_a=n!\prod_v\mu_{a_v}(\bar\rho_v)$, also when $p\mid n!$.
The local multiplicities are nonnegative and are positive exactly on
the supports in the statement by effectivity and
\cite[\S8.3]{EG23}.  This proves the equivalence.
\end{proof}

\section{Bounds for individual monodromy types}\label{sec:mono}

Keep $\rh,\lambda,\tau$ fixed. Write $R^{\pst}$ for the reduced flat
framed potentially semistable ring of this type, allowing arbitrary
monodromy. We keep the same twist when identifying it with a quotient
of $R^\square_{\bar s}$. A Weil--Deligne representation with inertia
$\tau$ has a nilpotent endomorphism $N$ commuting with inertia.
On the multiplicity space of each irreducible inertia constituent record
the partition given by the sizes of its Jordan blocks. Conjugate
constituents under Frobenius have the same partition. Let $Q$ denote
the resulting tuple, indexed by Frobenius orbits. A tuple is called
zero-monodromy if every part is one.

After splitting components, each irreducible component of
$\Sp R^{\pst}[1/p]$ has a well-defined generic tuple. Indeed, the
universal filtered module after a finite Galois extension has a monodromy
operator \cite[Theorem~2.5.5, proof of Theorem~2.7.6 and
Corollary~2.7.7]{Kis}, and the generic ranks of its powers on the
isotypic summands determine these partitions. One may first use a
common Tate twist to put all weights in the required interval.
We dualize the contravariant period module of that reference to use
covariant Weil--Deligne representations as in \cite[\S1.1.6]{Allen},
and undo the twist. This labels inertia by the original constituents.
Let $R_Q$ be the
reduced flat closure, in the framed spectrum, of the union of components
with generic tuple $Q$. In particular $R_Q=0$ for an absent tuple.
This definition uses the generic value even at intersections of components.
The rings $R^{\pst}$ and $R_Q$, when nonzero, have relative dimension $d$
\cite[Theorems~2.7.6 and 3.3.4]{Kis}. See also \cite[\S4]{Dotto}.

\paragraph{Virtual types.}
For this fixed $\tau$ let $\ts_P$ be the characteristic-zero compact
types indexed by the same tuples, as in
\cite[Theorem~3.7 and Proposition~4.3]{Shotton}. We use the full
multiplicities of \cite[Theorem~6.20 and Corollary~6.22]{Shotton},
which can exceed one off the diagonal. We use only the
characteristic-zero smooth representation theory in that reference,
transported through an isomorphism of algebraically closed coefficient
fields. For an irreducible generic smooth representation $\pi_Q$ with
the given inertia and monodromy tuple $Q$, put
\[
 H_{P,Q}=\dim\HH_{\Kc}(\ts_P,\pi_Q).
\]
The representations $\ts_P$ are typical for the specified inertial class
by \cite[Theorem~3.7(1)]{Shotton} (and the proof of
\cite[Theorem~6.20]{Shotton}).
The displayed integers depend only on $P,Q$ and form a product of
Kostka matrices, unitriangular in a suitable order. The minimal type
in the terminology of \cite[\S1.3]{Pyv} is the honest type with
one part per orbit. It occurs in every generic member of this block.
Define
\[
 \ts_Q^+=\sum_P (H^{-1})_{Q,P}\,[\ts_P],\qquad
 B_Q=\cyc_{\rh}\bigl(\red(L_\lambda\otimes\ts_Q^+)\bigr),
\]
extending reduction linearly using lattices. Thus the multiplicity of
$\ts_Q^+$ against $\pi_{Q'}$ is $\mathbf 1_{Q=Q'}$. In particular this
specifies the direction of inversion without a convention on the order
of partitions. In the single-orbit case these are Dotto's virtual test
classes \cite[\S\S3--4]{Dotto}, with the type choices made there; we
keep Shotton's and Dotto's (or Schneider--Zink's) compact-type
constructions distinct, since no identification of all candidate types
is needed and \eqref{eq:vis} below shows that $B_Q$ is independent of
which admissible family of types is used.

Use the patching data of Section~\ref{sec:cycles} (with its ordered
auxiliary localization). Let
$B=R^{\pst}\bt_{\cO}A$ and
$M_P=\M(L_\lambda\otimes\ts_P^\circ)$.
Call a component $D$ of $\Sp B$ supported if some $M_P$ is nonzero at
its generic point. Write $Q(D)$ for the tuple on its local factor, and
$[D_0]=[\cO(D)/\ww]_h$. All components here are horizontal.

\begin{theorem}\label{thm:mono}
For each tuple $Q$ one has
\begin{equation}\label{eq:bound}
             0\ \le\ B_Q\ \le\ [R_Q/\ww]_d
\end{equation}
coefficient by coefficient on the framed special fibre. More precisely,
\begin{align}
 j(B_Q)&=\sum_{\substack{Q(D)=Q\\D\ \mathrm{supported}}}[D_0],
 \label{eq:vis}\\
 j([R_Q/\ww]_d-B_Q)&=
     \sum_{\substack{Q(D)=Q\\D\ \mathrm{unsupported}}}[D_0].
 \label{eq:defect}
\end{align}
Consequently equality on the right in \eqref{eq:bound} is equivalent to
support on every product component of generic tuple $Q$.
\end{theorem}

We first verify that the ranks can be computed at classical points.
For purity in the next lemma we use absolute values under a single
fixed isomorphism $\overline{\mathbb Q}_p\simeq\mathbb C$.

\begin{lemma}\label{lem:pure}
A pure Weil--Deligne point on a component of the local generic fibre
has the generic monodromy tuple of that component.
\end{lemma}
\begin{proof}
Pass to a finite Galois extension $L/K$ trivializing the inertial type.
On one factor of the universal filtered module over the maximal unramified
subfield of $L$, take the linear Frobenius $U$ obtained by iterating
through the residue degree. Write $q_L$ for the residue cardinality.
Choose the convention $UN=q_L^{-1}NU$, replacing Frobenius by its
inverse if necessary. At a geometric point $z$ put
$P_z(T)=\det(T-U_z)$. For $i\ge1$ set
\[
 g_i(z)=\deg\gcd(P_z(T),P_z(q_L^{-i}T)).
\]
Since $N^i$ maps the generalized eigenspace at $\alpha$ to the one at
$q_L^{-i}\alpha$, its rank is at most $g_i(z)$, the sum over distinct
$\alpha$ of the smaller of the two multiplicities. The latter is upper
semicontinuous as the corank of a Sylvester matrix. At a specialization
$x$ of the generic point $\eta$ we therefore have
\[
 \operatorname{rank} N_x^i\le\operatorname{rank} N_\eta^i
        \le g_i(\eta)\le g_i(x).
\]

At a pure point $x$, Frobenius semisimplification preserves both the
polynomial and $N$. The pure parameter restricted to $L$ is a sum of
strings of eigenvalues with successive ratio $q_L^{-1}$ and with the
same midpoint in logarithmic absolute value. On any one orbit under
multiplication by $q_L$ these strings are nested intervals, including
possible repetitions. Indeed the absolute values distinguish the elements
of the orbit, and purity gives the same geometric mean for the two
endpoints of every string. Thus the number of strings containing both
$\alpha$ and $q_L^{-i}\alpha$ is the smaller multiplicity. Each contributes
one to the corresponding rank. This gives equality throughout.
The inertia projectors of the finite descent group split the module
over a sufficiently large coefficient field and commute with $N$.
Each individual rank can only drop at $x$. Since their sum does not
drop, none does. Dividing by the dimensions of the inertia irreducibles
recovers all the ranks on their multiplicity spaces.
\end{proof}

\begin{lemma}\label{lem:ranks}
For every $P$ the module $M_P$ is finite on $B$, and
\[
 \operatorname{rank}_D M_P=
 \begin{cases}
 H_{P,Q(D)}&\text{if }D\text{ is supported},\\
 0&\text{otherwise}.
 \end{cases}
\]
\end{lemma}
\begin{proof}
We give the common-point argument, extending the rank computation for
the minimal type in \cite[Propositions~5.4--5.5]{Pyv}.
By \cite[Lemma~5.1]{Pyv} the action on $M_P$ factors through $B$.
For this assertion one only needs the fixed inertial condition. In the
finite-level proof of \cite[Lemma~4.17(1)]{CEGGPS}, every
characteristic-zero eigensystem containing the test type has the
specified inertial restriction by typicality \cite[Theorem~3.7(1)]{Shotton}
and local-global compatibility. Hence the potentially semistable ideal
acts by zero, first at finite level by torsion freeness, then on the
patched module by passage to the limit. This argument applies equally to
the types of \cite[Definition~3.4 and Remark~3.7]{Dotto}.

If $B=0$, every $M_P$ vanishes and the assertion is vacuous.
Otherwise $B$ is reduced and equidimensional of dimension $h+1$.
Each nonzero $M_P$ is finite free over $S_\infty$, so is maximal
Cohen--Macaulay on $B$ by the parameter sequence in $S_\infty$.
In particular its support is a union of components. The image algebra
acting on $\bigoplus_P M_P$ is finite over $S_\infty$. For every
supported $D$, its component quotient is therefore finite over
$S_\infty$ and receives it injectively by equality of dimensions.
Lying over supplies a characteristic-zero closed point $y$ of $D$
above $\mathfrak a$ after inverting $p$. Enlarge the coefficient field
to contain its residue field. No claim about meeting this fibre is
needed on an unsupported component.

By the augmentation comparison in Proposition~\ref{prop:patch}, this
is a classical eigensystem with the given algebraic weight and auxiliary
data. In particular it comes from a cuspidal representation with generic
smooth local factor $\pi_y$ at $v_0$. We recall the multiplicity argument.
The residual representation on $G_F$ is absolutely irreducible, excluding
a proper isobaric sum under base change. The Galois point determines the
cuspidal base change by strong multiplicity one. The other finite factors
contribute multiplicity one by the ordered choice and the fixed crystalline
types, as in Lemma~\ref{lem:ordered}. The archimedean coefficient is
fixed. Equivalently, \cite[Proposition~5.4]{Pyv} identifies the locally
algebraic vectors at the augmentation point with the tensor of the
smooth and algebraic local representations, with multiplicity one.
In applying this assertion one can use the minimal type, since it occurs
in every generic member of the block. Thus for every $P$, including
ones absent at $y$,
\[
 \dim_{\kappa(y)} M_P\otimes_B\kappa(y)
   =\dim\HH_{\Kc}(\ts_P,\pi_y).
\]
Indeed dualizing the fibre gives the test space in the augmented
eigenspace, as in \cite[proof of Theorem~5.3]{CEGGPS}. Taking the
locally algebraic part cancels the common algebraic factor by absolute
irreducibility. Equivalently one restricts to a sufficiently small open
subgroup on which the finitely many smooth vectors involved are fixed,
then uses Zariski density in the algebraic group.

By \cite[Lemma~1.1.3]{Allen}, the Frobenius semisimplification is
generic. A nonzero map of Weil--Deligne representations to the Tate
twist would remain nonzero on Frobenius semisimplifying, by functoriality
of the Jordan decomposition. Thus the original parameter is generic
as well, and the local point is regular by \cite[Theorem~1.2.7]{Allen}.
The auxiliary generic fibre is regular,
so $B$ is regular at $y$ by \cite[Corollary~A.2]{CEGGPS} applied on
a principal open regular neighbourhood containing the local image of $y$
inside the regular locus. Each $M_P$ localized
there is zero or free by localization of maximal Cohen--Macaulay modules
and Auslander--Buchsbaum. Its fibre dimension at $y$ thus computes
its rank on $D$. Finally, local-global compatibility
\cite[Theorem~1.1]{Car} and temperedness \cite[Theorem~1.2]{Car12}
(with the case $n=1$ following directly from local class field theory)
give the purity used in Lemma~\ref{lem:pure}.
Indeed the tempered parameter has strings of common central absolute
value, and the normalization twist rescales them all alike. This is the
string description in \cite[Lemma~1.4(1)--(3)]{TY}, for which here
one complex embedding suffices. The tuple is $Q(D)$, since the
product component dominates its local factor. This proves the rank formula.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:mono}]
Apply \eqref{eq:special} to each $M_P$ and use \eqref{eq:any} and
Lemma~\ref{lem:ranks}. We obtain
\[
 j\bigl(\cyc_{\rh}(\red(L_\lambda\otimes\ts_P^\circ))\bigr)
   =\sum_{D\ \mathrm{supported}} H_{P,Q(D)}[D_0].
\]
Multiplying these identities by $H^{-1}$ gives \eqref{eq:vis}.
The reduced flat product $R_Q\bt_{\cO}A$ has as components exactly
the $D$ with $Q(D)=Q$, each with generic length one. Apply
\eqref{eq:special} to this ring and subtract \eqref{eq:vis} to get
\eqref{eq:defect}. Now $j$ reflects effectivity. Every $[D_0]$ is
nonzero and effective by flatness, locality and the dimension formula,
so no missing component can give equality.
\end{proof}

\begin{corollary}\label{cor:exists}
With the fixed auxiliary data of Section~\ref{sec:cycles}, $B_Q\ne0$
if and only if there is a characteristic-zero localized automorphic
eigensystem with the specified Hodge and inertial types and monodromy
tuple $Q$ at $v_0$.
\end{corollary}
\begin{proof}
A nonzero cycle gives a supported component in \eqref{eq:vis}. Its
augmentation point in Lemma~\ref{lem:ranks} has the required tuple.
Conversely such a form occurs in the minimal type, hence yields an
augmentation point on a supported component. Lemma~\ref{lem:pure}
identifies the tuple and \eqref{eq:vis} gives nonvanishing.
\end{proof}

\begin{corollary}[Division algebras]\label{cor:division}
Let $\mathcal D/K$ be a central division algebra of degree $n$.
Dotto's transfer $\mathrm{JL}_p$ followed by $\cyc_{\rh}$ is effective
on every irreducible mod $p$ weight of $\cO_{\mathcal D}^{\times}$.
For a discrete series inertial type $\tau$ and labelled weight $\lambda$,
its value on the reduction of Dotto's $\sigma_{\mathcal D}(\tau,\lambda)$
is bounded above by the special cycle of the generically discrete series
locus, with reduced flat closure.
\end{corollary}
\begin{proof}
Use the single-orbit type choices of \cite[Definition~3.4]{Dotto}.
Their multiplicities follow from the Hom identification in the proof
of \cite[Proposition~3.6]{Dotto} and the Kostka calculation in its
\S4. By \cite[Theorem~5.3]{Dotto} the transfer of the indicated reduction
is the reduction of the virtual type for the partition with one part,
times the algebraic factor. Theorem~\ref{thm:mono} applies.
Every irreducible mod $p$ weight factors through the multiplicative
group of the residue field, since the principal units are pro-$p$.
It is a character, and its Teichm\"uller lift is a compact type by
\cite[Lemma~5.1 and Definition~5.2]{Dotto}. Take $\lambda=0$.
Here we use Dotto's representation-theoretic transfer \cite[Theorem~5.3]{Dotto}.
On the Galois side the locus throughout is our $R_Q$ for the one-part
partition on the multiplicity space, using covariant inertia $\tau$ and
the positive Hodge convention of Section~1.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}